\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=158mm,height=239mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{
  pdftitle={Proof of Je\'smanowicz's conjecture},
  pdfauthor={Caiwu Gu},
  pdfsubject={Exponential Diophantine equations and Pythagorean triples},
  pdfkeywords={Pythagorean triples, height inequalities, Runge's method}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\jes}{Je\'smanowicz}
\newcommand{\lean}[1]{\texttt{\small #1}}
\newcommand{\codebase}{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal}
\newcommand{\src}[2]{\href{\codebase/#1.lean}{\lean{#2}}}
\newcommand{\note}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\vp}{v_p}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\CC}{\mathbb C}
\allowdisplaybreaks[1]

\title[Je\'smanowicz's conjecture]{Proof of Je\'smanowicz's conjecture}
\author{Caiwu Gu}
\address{Institute of Mathematical Sciences, ShanghaiTech University, Shanghai 201210, China}
\email{gucw2025@shanghaitech.edu.cn}
\date{December 17, 2026}

\begin{document}
\begin{abstract}
We prove that if $X,Y,W$ are positive integers with $X^2+Y^2=W^2$,
then the only positive integer solution of $X^x+Y^y=W^z$ is
$(x,y,z)=(2,2,2)$. We specialize a cyclic height inequality from
OpenAI's Lean development of Beal's conjecture. After removing the
common scale, the variable loss is at most five sixths of the
logarithm of one primitive leg. For $z\ge9$ this gives a finite
search independent of the scale. For $z\le8$ we give explicit
Runge certificates. A separate computation extends the argument
without the height estimate through $z=11$.
\end{abstract}
\maketitle

\section{Introduction}

Let $X,Y,W$ be the sides of an integer right triangle, with hypotenuse
$W$. The Pythagorean identity gives one solution of
\[
                         X^x+Y^y=W^z.
\]
Multiplying all three sides by the same integer preserves this solution.
For unequal exponents the common factor enters the three terms with
different powers. The question is whether any choice of this factor
can give a second solution.

\note{Background.}
\jes\ \cite{Jes} posed the uniqueness problem in 1956.
For primitive triples, Styer \cite{Styer} proved uniqueness whenever
one leg is at most $10^6$. Pineda Montoya \cite[Theorems 1.1--1.3]{PM}
proved effective finiteness for bounded $z$ and excluded all exceptions
with $z\le8$, including nonprimitive triangles. His treatment of
unbounded $z$ uses an additional hypothesis on dihedral heights.
We use his reductions and Runge construction. For the height estimate
we use the cyclic inequality in the Lean development of Beal's
conjecture \cite{OAI}.

\note{Result.}
We prove the following statement with no restriction on the common
divisor of the three sides.
\begin{theorem}\label{thm}
Let $X,Y,W$ be positive integers with $X^2+Y^2=W^2$. Then for positive
integers $x,y,z$,
\[
             X^x+Y^y=W^z\quad\Longleftrightarrow\quad (x,y,z)=(2,2,2).
\]
\end{theorem}

Call a solution other than $(2,2,2)$ an \emph{exception}. Put
$s=\min(x,y)$ and $t=\max(x,y)$. We call $(s,z,t)$ its
\emph{signature}. A second result isolates the range that we can
settle by elementary estimates and exact computation alone.

\begin{theorem}\label{thm:runge}
Every exception with $z\le12$ must satisfy
\[
                    (s,z,t)=(11,12,13),\qquad W>2^{31}.
\]
\end{theorem}

In particular, the proof of Theorem~\ref{thm:runge} settles $z\le11$
without the height inequality. Theorem~\ref{thm} also covers the
remaining signature.

\note{Proof overview.}
Order the legs so that $X$ carries exponent $t$. Write
$(X,Y,W)=n(d,e,c)$ with $\gcd(d,e)=1$. In the main case $s<z<t$,
the primes of $n$ divide $e$. Separating their full contribution
$e_2$ to $e=e_1e_2$ gives
\[
             e_1^s+d^t n^{t-z}=c^z,\qquad e_2^s=n^{z-s}.
\]
The terms of the sum are coprime. When $z\ge9$, every prime divisor of
their product with multiplicity less than six divides $e$.
We can therefore bound the variable loss in the cyclic inequality by
$(5/6)\log e$, even when $s=1$. This bounds $z$ and $c$ independently
of $n$. The second identity then gives all possible scales.

For $z\le8$ we work with the full sides. For each remaining
signature we construct an integer polynomial in the three sides. Its Laurent
expansion along the positive real branch at infinity gives a nonzero
value of absolute value less than one. A weighted norm bounds the
tail uniformly. In ten further cases with $z=12$ we combine a
congruence sieve with interval estimates.

\note{Organization.}
Section~\ref{sec:order} gives the elementary reductions.
Sections~\ref{sec:estimate} and~\ref{sec:large} treat the height
estimate and the range $z\ge9$. Sections~\ref{sec:small}
and~\ref{sec:cert} give the Runge argument and finish the proof of
Theorem~\ref{thm}. Section~\ref{sec:extended} proves
Theorem~\ref{thm:runge}. Appendix~\ref{sec:direct} derives the height
estimate needed here directly from the local tests for the cyclic
inequality. Appendix~\ref{sec:reproduce} describes the computations.

\section{Preliminaries}\label{sec:order}

Interchange the legs if necessary. An exception then satisfies
\begin{equation}\label{eq:system}
       X^2+Y^2=W^2,\qquad X^t+Y^s=W^z,\qquad 1\le s\le t.
\end{equation}
Let $n=\gcd(X,Y)$. Since $n^2\mid W^2$, we may write
$(X,Y,W)=n(d,e,c)$. The integers $d,e,c$ are pairwise coprime.
In particular $c$ is odd, $c\ge5$ and $d,e\ge3$. For a prime $p$
we normalize $v_p(p)=1$ and put $v_p(0)=+\infty$. The following
reductions are adapted from \cite[\S2]{PM}.

Since $X+Y>W$, we have $z\ge2$. For $z>2$ the fractions $X/W,Y/W$
lie in $(0,1)$ and the sum of their $z$th powers is less than one.
Hence $t>z$. For $z=2$, if $t\le2$ then equality forces $s=t=2$.
Finally $X^2=(W-Y)(W+Y)>W$ and $X^t<W^z$. Thus
\begin{equation}\label{eq:order}
                         2\le z<t<2z.
\end{equation}

\begin{lemma}\label{lem:cases}
For an exception, $s=z$ is impossible. If $s>z$, then $n=1$ and
$W\le2^{(z+1)/2}$. If $s<z$, there is a factorization $e=e_1e_2$ with
\begin{equation}\label{eq:split}
  \gcd(e_1,e_2)=1,\qquad e_2^s=n^{z-s},\qquad
              e_1^s + d^t n^{t-z}=c^z.
\end{equation}
The three terms in the last equation are pairwise coprime.
\end{lemma}

\begin{proof}
If $s=z$, then $d^t n^{t-z}=c^z-e^z$ divides $c^{2z}-e^{2z}$.
For every prime $p\mid d$, lifting the exponent gives
\[
              \vp(c^{2z}-e^{2z})=2\vp(d)+\vp(z).
\]
Here the bases are $c^2$ and $e^2$. At $p=2$ both are $1$ modulo $8$,
so the same formula holds. The valuation rule follows by factoring a
power difference for exponents prime to $p$ and using the binomial
theorem for an exponent $p$. Thus $d^{t-2}\mid z$, impossible since
$d^{t-2}\ge3^{z-1}>z$.

Suppose $s>z$. The larger leg is at least $W/\sqrt2$, and contributes
at least $(W/\sqrt2)^{z+1}$, proving the bound on $W$. If $t>s$ and
$n>1$, then
\[
                 c^z=n^{s-z}\bigl(d^t n^{t-s}+e^s\bigr).
\]
Every prime of $n$ divides $c$, and the expression in parentheses is a unit at that
prime. Write $c=c_1c_2$, where $c_2$ is the largest divisor of $c$ supported on primes
of $n$. Then $n^{s-z}=c_2^z$ and
$c_1^z\ge\max(d,e)^s\ge(c/\sqrt2)^s>(c/2)^z$, contradicting $c_2\ge2$.

If $t=s>z$, the integer $d^t+e^t$ divides $c^z$. At every prime $p$
dividing this sum, $d/e$ has order four modulo $p$ since $p$ is odd
and $(d/e)^2\equiv-1$. Thus $t=2h$ with $h$ odd and $h\ge3$. Lifting
the exponent gives $\vp(d^t+e^t)=2\vp(c)+\vp(h)$ at all such primes.
This implies $d^t+e^t\mid c^2h$, whereas
$d^t+e^t\ge(c^2/2)^h>c^2h$ for $c\ge5$, $h\ge3$.

Finally, if $s<z$, divide by $n^s$ to obtain
\[
                   e^s=n^{z-s}(c^z-d^t n^{t-z}).
\]
Every prime of $n$ divides $e$, hence is prime to $c$ and to the
factor in parentheses. Taking for $e_2$ the largest divisor of $e$ supported on primes
of $n$ gives \eqref{eq:split}. The primes of $e_1$ are prime to both $d$
and $n$. Thus the two summands are coprime, and so each is coprime
to their sum.
\end{proof}

\section{A height estimate for coprime sums}\label{sec:estimate}

All logarithms are natural. We first state the precise consequence of
the cyclic inequality that we use. For positive integers $A,B$, set
\[
   H_\infty(A,B)=\max\{9,\log(A^{1/3}+B^{1/3})\}.
\]
The constant $9$ here is an archimedean lower bound. The valuation
threshold below is a separate parameter.

\begin{prop}\label{prop:height}
Let $A+B=C$ with $A,B$ coprime positive integers. Assume that
$v_p(C)\ge9$ for every $p\mid C$. If $E$ is a positive integer
such that $v_p(AB)\ge6$ whenever $p\mid AB$ and $p\nmid E$, then
\begin{equation}\label{eq:height}
 \frac{11}{24}\log C-\frac56\log E
       \ \le\ H_\infty(A,B)+3.002 .
\end{equation}
\end{prop}

\subsection{The cyclic inequality in degree six}
We spell out the specialization of the external theorem, since both
the coefficient of $\log C$ and the cost at primes of $AB$ matter
in this problem.

For each prime $p$, use the extension of $v_p$ to $\CC_p$, the
completion of $\overline{\QQ}_p$, with $|u|_p=p^{-v_p(u)}$.
A \emph{jet} at $p$ is a map
$\partial\colon\overline{\QQ}_p\to\CC_p$ such that
\begin{align*}
 |\partial(u+v)-\partial u-\partial v|_p&\le\max(|u|_p,|v|_p),\\
 |\partial(uv)-u\partial v-v\partial u|_p&\le |u|_p|v|_p .
\end{align*}
This is the definition in \src{Jets}{Jets.lean} of \cite{OAI}.
For $M\ge3$ put
\[
 \lambda_+=(3/4)^{1/8},\qquad \lambda_-=12^{-1/8},\qquad q=31/8,
 \qquad
 J(M)=\frac{\sqrt{q(1-M^{-2})}(\lambda_++\lambda_-)-2}{q-1}.
\]

\begin{lemma}[Degree-six input from {\cite{OAI}}]\label{lem:fiber}
Let $A+B=C$ with $A,B$ coprime positive integers. Suppose that
$M\ge3$ and
\[
               j\le\frac23(1-1/M),\qquad j\le J(M).
\]
Let $(\tau_p)_p$ be a finitely supported family of nonnegative real
numbers. Suppose that for every prime $p$ and every jet at $p$ the
following conditions hold.
\begin{enumerate}
\item For $m=A,-B$ and $r=v_p(m)$,
\[
       v_p(\partial m)\ge r-1,\qquad
       v_p(\partial m)\ge r-(\tau_p+r/6).
\]
\item For $h=v_p(C)$ we have $h=0$ or $h\ge M$, and
$v_p(\partial C)\ge h-1$.
\end{enumerate}
Then
\[
            j\log C-\sum_p\tau_p\log p
                \le H_\infty(A,B)+3.002 .
\]
\end{lemma}

\begin{proof}
We apply \src{Cyclic/FiberGlobal}{Cyclic.Fiber.bound} in the namespace
\lean{OAI.NumberTheory.Beal}. Its global hypothesis is
\src{Cyclic/Global}{Global Shape.Local}. As in \src{Main}{Main.lean},
this follows from \src{Cyclic/Bridge}{global\_of\_spectral} applied to
\src{SpectralBound/Inequality}{Spectral.inequality} and
\src{Cyclic/LocalEstimate}{localBridge}.

Choose \lean{Fiber.six}. We verify the three parts of the application.

\smallskip
\noindent\emph{(i) Numerical parameters.}
In \src{Cyclic/FiberLocal}{Fiber.Valid} the minimum threshold is $3$
and the cap is $2/3$. Write $D=(M-1)/M$. By
\src{Cyclic/Cover}{Shape.weightLog} and
\src{Cyclic/Local}{Shape.score}, the two scores at depth one are
\[
        \frac{2}{q-1}\bigl(\lambda_\pm\sqrt{qD(2-D)}-1\bigr).
\]
Their mean is $J(M)$, since $D(2-D)=1-M^{-2}$. This gives exactly
the stated restrictions on $M,j$.

\smallskip
\noindent\emph{(ii) The family and its archimedean bound.}
Use a one-element index set and the pair $(A,-B)$.
The entries are nonzero and distinct, and the ratio is rational.
This verifies \src{Cyclic/FiberGlobal}{Fiber.Family}, since the
extra restriction on opposite entries applies only in degree three.
The quantity \lean{Fiber.arch} is $\log(A^{1/3}+B^{1/3})$ in every
complex embedding. We may therefore take $H_\infty(A,B)$.

\smallskip
\noindent\emph{(iii) Local bounds and summation.}
Put $g_p=jv_p(C)-\tau_p$. Condition (1) gives
\src{Cyclic/FiberLocal}{Fiber.Pays} for both entries with the same
cost $\tau_p$. Their valuations have minimum zero.
The difference of the entries is $C$, so condition (2) supplies the
remaining valuation and jet bounds in \lean{Fiber.Input.mk}.
The last inequality there holds with equality. These checks hold in
every $p$-adic embedding because the entries are rational. Assigning
$g_p$ to the single index also gives equality in the local averaging
condition of \lean{Fiber.bound}.

The support of $g$ is finite. Prime factorization gives
$\sum_p g_p\log p=j\log C-\sum_p\tau_p\log p$. Hence the theorem
bounds this sum by $H_\infty(A,B)+\text{\lean{six.expense 1}}$.
The expense is at most $3.002$ by
\src{Cyclic/FiberNumbers}{Fiber.expense\_six}.
\end{proof}

\subsection{Specialization to integers}

\begin{lemma}\label{lem:jets}
For every nonzero integer $m$ and every jet at $p$,
\[
               v_p(\partial m)\ge\max\{0,v_p(m)-1\}.
\]
\end{lemma}
\begin{proof}
The product estimate at $(0,0)$ and $(1,1)$ gives $\partial0=0$
and $|\partial1|_p\le1$. Apply the sum estimate to $1+(-1)$ and
then repeatedly add $1$ or $-1$. This gives $|\partial m|_p\le1$
for every integer $m$.

Let $r=v_p(m)>0$. The case $r=1$ follows already. If $r\ge2$,
write $m=pu$. By induction $v_p(\partial u)\ge r-2$.
The two terms $p\partial u$ and $u\partial p$ have valuation at least
$r-1$, and the error in the product estimate has valuation at least
$r$. This proves the claim.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:height}]
Set $M=9$ and $j=11/24$. Clearly $j<(2/3)(8/9)$. Moreover,
\[
 J(9)=\frac8{23}\left[\frac{\sqrt{310}}9(\lambda_++\lambda_-)-2\right]
 >\frac8{23}\left[1.9563(0.9646+0.7329)-2\right]>0.459>j .
\]
The three lower bounds follow by squaring or taking eighth powers.

Take $\tau_p=(5/6)v_p(E)$. For $m=A,-B$ let $r=v_p(m)$.
If $r>0$, either $r\ge6$ or $p\mid E$. Thus
$\tau_p+r/6\ge1$. Lemma~\ref{lem:jets} gives both estimates in
condition (1) of Lemma~\ref{lem:fiber}, also when $r=0$.
It gives the jet estimate for $C$ as well. Applying
Lemma~\ref{lem:fiber} and summing the costs proves \eqref{eq:height}.
\end{proof}

\note{A sharper cost.}
The same proof allows us to replace $(5/6)\log E$ in
\eqref{eq:height} by
\[
                 \sum_{p\mid AB}\max\{0,1-v_p(AB)/6\}\log p .
\]
Indeed, take the indicated maximum as $\tau_p$ on the primes of $AB$
and zero elsewhere. By coprimality, if $r>0$ then $r=v_p(AB)$.

\section{The range \texorpdfstring{$z\ge9$}{z at least nine}}\label{sec:large}

\begin{prop}\label{prop:large}
There are no exceptions with $z\ge9$.
\end{prop}

\begin{proof}
Let $H=z\log c$. By Lemma~\ref{lem:cases} it suffices to consider
$s<z$ and $s>z$.

\smallskip
\noindent\emph{(i) The case $s<z$.} Use \eqref{eq:split} in
Proposition~\ref{prop:height}, taking
\[
         A=e_1^s,\qquad B=d^t n^{t-z},\qquad C=c^z,\qquad E=e.
\]
Indeed, every prime of $e_1n$ divides $e$. A prime of $AB$ outside
$e$ must therefore divide $d$, where its multiplicity in $B$ is at
least $t\ge10$. This is the step that makes the bound uniform in $n$.
Since $A=e_1^s<c^{z-1}$, we have $A/C<1/c$. Also $B<C$, so
\[
 \log(A^{1/3}+B^{1/3})\le H/3+\log(1+c^{-1/3})<H/3+c^{-1/3}.
\]
Using $e<c$ in \eqref{eq:height}, we obtain the alternatives
\begin{align}
 \left(\frac{11z}{24}-\frac56\right)\log c&<12.002, \label{eq:large1}\\
 \left(\frac z8-\frac56\right)\log c&<3.002+c^{-1/3}.\label{eq:large2}
\end{align}
The first alternative comes from the constant $9$ in $H_\infty$.
For the second, the coefficient of $H$ is $11/24-1/3=1/8$.
If $z\ge25$, the left side of \eqref{eq:large2} exceeds
$(55/24)(8/5)>3.66$, whereas its right side is below $3.602$.
If $c\ge 2^{16}$, the left side is at least
$(7/24)\log(2^{16})>3.20$ and the right side is below $3.027$.
Under either hypothesis the left side of \eqref{eq:large1} is
greater than $16$, using $\log5>1.6$ and $\log2>0.693$. Thus
\begin{equation}\label{eq:limits}
                 9\le z\le24,\qquad 5\le c<65\,536 .
\end{equation}

\smallskip
\noindent\emph{(ii) The case $s>z$.}
Here $n=1$ by Lemma~\ref{lem:cases}. Apply Proposition~\ref{prop:height} to
$e^s+d^t=c^z$ with $E=1$. The logarithmic term is at most $H/3+\log2$.
Hence either $(11/24)H\le12.002$ or $H/8\le3.002+\log2$, so $H<30$.
This gives $z\le18$ and $c<29$.

\smallskip
\noindent\emph{(iii) Finite verification.}
The script \lean{verify\_finite.py} generates the primitive triples
$(u^2-v^2,2uv,u^2+v^2)$ with $u>v>0$ coprime of opposite parity and
uses both leg orders. In \eqref{eq:limits} there are $10\,428$ such
triangles before ordering. For each $s<z$ and each $p^a\Vert e$, one
may omit the prime from $e_2$, or include all of $p^a$ provided that
$z-s\mid sa$. Inclusion contributes $p^{sa/(z-s)}$ to $n$. These
choices enumerate all scales by \eqref{eq:split}. Compare
\[
             d^z(dn)^{t-z}\quad\text{with}\quad c^z-(e/e_2)^s
\]
for $z<t<2z$. Once the left side exceeds the right side, it continues
to do so because the next step multiplies it by $dn>1$. There are $5\,172\,288$
choices with $n=1$ and $10\,290\,783$ with $n>1$, and $24\,089\,523$
comparisons. None is an equality. For $s>z$ the script checks the
slightly larger box $c\le29$, $9\le z\le18$, $z<s\le t<2z$.
No equality occurs in these $8\,850$ comparisons.
\end{proof}

\section{The range \texorpdfstring{$2\le z\le8$}{two through eight}}\label{sec:small}

We work throughout with the full sides in \eqref{eq:system}.
We give a separate calculation for the range already established by
Pineda Montoya \cite[Theorem 1.2]{PM}. Its analytic estimates will
also apply to the larger exponents in Section~\ref{sec:extended}.

\subsection{Finite triangles and signatures}
First consider all integer right triangles
with $W\le 65\,536$. Taking all multiples of primitive triangles with
$nc\le65\,536$ gives $101\,364$ triangles up to interchange of the
legs. For each $2\le z\le8$, the program \lean{verify\_finite.py}
tests whether $W^z-X^x$ belongs to $\{Y^y:1\le y\le15\}$ for every
$1\le x<2z$. This covers both leg orders by \eqref{eq:order}.
The only equalities have $x=y=z=2$.

Suppose now that $W>65\,536$. Lemma~\ref{lem:cases} gives $s<z$.
Put $g=\gcd(z,t)$. The difference $W^z-X^t$ is a difference of
positive $g$th powers, hence is at least $W^{z-z/g}$ by factorization.
As the difference equals $Y^s<W^s$, it suffices to consider
\begin{equation}\label{eq:signatures}
        2\le z\le8,\qquad z<t<2z,\qquad z-z/g<s<z .
\end{equation}
There are $114$ triples $(s,z,t)$ in this list. We verify them directly
by an adaptation of \cite[\S\S4--5]{PM}.

\subsection{The positive branch at infinity}
In this subsection take any $2\le z<t<2z$ and $1\le s<z$.
Write $w=W^{-1/t}$, $D=Xw^z$, $T=Yw^t$, $h=t(z-s)$ and
$\nu=2(t-z)$. Whenever $W>2^t$ we have $0<w<1/2$. The two equations become
\begin{equation}\label{eq:series}
                D^t=1-w^hT^s,\qquad T^2=1-w^\nu D^2 .
\end{equation}
There is a unique pair of formal power series with constant terms $1$
satisfying \eqref{eq:series}. Each new coefficient is determined by the
lower ones, with divisors $t$ and $2$, respectively.

\begin{lemma}\label{lem:norm}
For $R=2/3$ put $\|F\|_R=\sum_i |[w^i]F|R^i$.
The series satisfy
\[
                  \|D-1\|_R\le1/5,\qquad \|T-1\|_R\le2/5 .
\]
For $0<w\le1/2$ they give the normalized coordinates of any
positive solution of \eqref{eq:system}.
\end{lemma}
\begin{proof}
Iterate the two roots of \eqref{eq:series} with constant term $1$,
starting from $(1,1)$. For $0<a<1$ the nonconstant coefficients
of $(1-u)^a$ are negative. Thus, by submultiplicativity,
$\|(1-F)^a-1\|_R\le1-(1-\|F\|_R)^a$ if $\|F\|_R<1$ and $F(0)=0$.
The two claimed bounds are preserved, since
\begin{align*}
 R^h(7/5)^s &\le (2/3)^t(7/5)^{t-2}\le56/135<1-(4/5)^t,\\
 R^\nu(6/5)^2 &\le16/25=1-(3/5)^2 .
\end{align*}
Here $h\ge t\ge3$, $s\le t-2$ and $\nu\ge2$. The coefficients
stabilize in each degree since both substitutions increase the order
of any difference. Passing to the limit on finite partial sums and then
increasing their length proves the bounds.

In particular $4/5\le D\le6/5$ and $T>0$. Any positive solution also
has $D,T<1$ and $D^t\ge1-2^{-t}>(4/5)^t$. On $[4/5,6/5]$ the function
$u^t+w^h(1-w^\nu u^2)^{s/2}$ is strictly increasing. Indeed, since $1-w^\nu u^2\ge16/25$,
\[
 s w^{h+\nu}u(1-w^\nu u^2)^{s/2-1}
 \le (3/2)s\,2^{-t-2}<t(4/5)^{t-1}\le tu^{t-1}.
\]
Thus $D$ is unique, and the positive square root determines $T$.
\end{proof}

\section{Checking the polynomial certificates}\label{sec:cert}
\subsection{The certificate criterion}
For each triple in \eqref{eq:signatures} the file \lean{certificates.json}
records an integer polynomial of the form
\[
 P=\sum a_{ijk}X^iW^jY^k=\sum a_{ijk}w^{-p}D^iT^k
   =\sum_{b\ge-J}c_bw^b,\qquad p=iz+t(j+k),\quad J=\max p .
\]
For example, for $(s,z,t)=(1,3,5)$ a certificate is
\[
             -X^2-3WY+3W^2-4X^3Y+12X^3W+16XW^2Y-16XW^3.
\]
Its expansion starts with
$-3w^2/32+w^4/2-13w^6/128$. The first nonzero term shows that $P$
cannot vanish for sufficiently small positive $w$. We need a bound
that works all the way up to the cutoff.

For a cutoff $B\ge2^t$ we consider $W>B$. Let $U$ be the smallest
positive multiple of $10^{-4}$ with
$BU^t\ge1$, so $0<w<U\le1/2$. By Lemma~\ref{lem:norm},
\[
  \sum_{b\ge-J}|c_b|R^b
  \le M:=\sum |a_{ijk}|(6/5)^i(7/5)^k R^{-p}.
\]
For $0<w\le U$ and $K\ge1$ this gives
\begin{equation}\label{eq:tail}
           \sum_{b>K}|c_b|w^b\le M(w/R)^{K+1}.
\end{equation}
The verifier starts at $K=32$ and increases $K$ by $16$ until
$M(U/R)^{K+1}<10^{-18}$. It verifies that $c_b=0$ for
$b\le0$, finds the first nonzero index $\ell\le K$, and checks
\begin{equation}\label{eq:certificate}
 \begin{gathered}
 L=|c_\ell|U^\ell,\qquad
 F=\sum_{\ell<b\le K}|c_b|U^b+M(U/R)^{K+1},\\
 F<L,\qquad L+F<1.
 \end{gathered}
\end{equation}
Writing $\rho=w/U$, we have
$|P-c_\ell w^\ell|\le \rho^{\ell+1}F$ by \eqref{eq:tail}. Hence
\[
            0<\rho^\ell(L-\rho F)\le |P|\le\rho^\ell(L+\rho F)<1 .
\]
This is impossible for integer $X,Y,W$.

For instance, in the example $(1,3,5)$ with $B=2^{16}$ we get
$J=18$, $U=1089/10000$ and $K=32$. The two checks give
$L+F<0.001183$ and $F/L<0.063404$.

\subsection{Exact coefficient calculation}
The program \lean{verify\_certificates.py} substitutes $w=2t\,u$ in
\eqref{eq:series}. It computes the coefficients of $D$ and $T$ in $u$
through degree $J+K$. To explain the recurrence, let $V$ denote either
series and let $V_{<n}$ denote its truncation below degree $n$. Since
$V(0)=1$, for $n\ge1$ and $a\ge1$ we have
\[
       [u^n]V^a=[u^n](V_{<n})^a+a[u^n]V .
\]
The right sides of \eqref{eq:series} in degree $n$ depend only on
earlier coefficients because $h,\nu>0$. The identity with $a=t$
for $D$ and $a=2$ for $T$ thus determines the two new coefficients.
The program checks that each integer division has zero remainder.
The same identity updates all smaller powers needed for the monomials.

The entry at index $J+b$ for the polynomial $w^JP$ is
$c_b(2t)^{J+b}$. Dividing by $(2t)^{J+b}$ recovers $c_b$ exactly.
The bounds in \eqref{eq:certificate} are then rational comparisons.

\subsection{Verification through exponent eight}
We take $B=2^{16}$. Since $t\le15$, we have $B\ge2^t$.
The following table gives the results of the exact checks.
The last two columns give upper bounds rounded up to six decimal places.
\begin{center}
\small
\begin{tabular}{rrrrrrr}
\toprule
$z$ & Polynomials & Terms & Max.\ $J$ & Max.\ $K$ & Max.\ $L+F$ & Max.\ $F/L$\\
\midrule
2 & 1 & 12 & 9 & 32 & .000016 & .085185\\
3 & 4 & 48 & 19 & 32 & .003412 & .087875\\
4 & 7 & 123 & 31 & 64 & .748594 & .552289\\
5 & 16 & 350 & 52 & 96 & .391901 & .681869\\
6 & 15 & 533 & 75 & 144 & .772605 & .753794\\
7 & 36 & 1\,415 & 102 & 224 & .640532 & .787428\\
8 & 35 & 1\,880 & 144 & 320 & .786454 & .777104\\
\bottomrule
\end{tabular}
\end{center}

The calculation covers all $114$ signatures in \eqref{eq:signatures}.

\begin{proof}[Proof of Theorem~\ref{thm}]
Every exception satisfies \eqref{eq:order}.
Proposition~\ref{prop:large} rules out $z\ge9$. For $2\le z\le8$,
Section~\ref{sec:small} excludes the triangles with $W\le2^{16}$
and reduces every larger triangle to \eqref{eq:signatures}.
For each of these signatures the verified inequalities
\eqref{eq:certificate} contradict the integrality of $P$.
Conversely, $(2,2,2)$ is a solution by the Pythagorean identity.
\end{proof}

\section{An extended Runge calculation}\label{sec:extended}

We now prove Theorem~\ref{thm:runge} using only
Sections~\ref{sec:order}, \ref{sec:small} and~\ref{sec:cert}
and the additional computations below. Fix $9\le z\le12$.
Lemma~\ref{lem:cases} excludes $s=z$. If $s>z$, the same lemma
gives $W\le2^{(z+1)/2}$. We check all positive integer right triangles
up to $W=2^{\lceil(z+1)/2\rceil}$ and all $z<s\le t<2z$ directly.
There are no exceptions. Hence we may assume $s<z$.

\subsection{The finite range}
For the cutoff $B$ in the table below we first consider $W\le B$.
Since $Y^s<W^{z-1}$,
\[
                 (W-1)^z<W^z-W^{z-1}<X^t<W^z.
\]
Thus $W=\lfloor\sqrt[z]{X^t}\rfloor+1$. For each $z<t<2z$, the
program \lean{extended\_finite.py} enumerates all positive $X$ with
$X^t<B^z$. It computes $W$ by an exact integer root and tests whether
$W^2-X^2$ is a square. For every square it tests $1\le s<z$.
The count in the fourth column includes repetitions across exponents.
No exception occurs.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$z$ & $B$ & Pairs $(t,X)$ & Triangles & Ordinary certificates & Other certificates\\
\midrule
 9 & $2^{26}$ & 14\,802\,353 & 21 & 52 & 0\\
10 & $2^{29}$ & 113\,283\,237 & 32 & 53 & 0\\
11 & $2^{29}$ & 136\,550\,683 & 27 & 100 & 0\\
12 & $2^{31}$ & 557\,266\,991 & 46 & 54 & 10\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The range above the cutoff}
For $W>B$ the same factorization as in Section~\ref{sec:small}
gives $z-z/\gcd(z,t)<s<z$. These inequalities leave respectively
$52,53,100,65$ signatures. The file \lean{extended.json} contains
one polynomial for each of these except $(11,12,13)$. Since $B\ge2^{2z-1}$, the bound
$U\le1/2$ holds throughout. For the $259$ ordinary certificates, namely
those with $(z,t)\ne(12,13)$, the verifier checks
\eqref{eq:certificate}. Over these certificates,
\[
              L+F\le0.801735,\qquad F/L\le0.893522 .
\]

\subsection{The ten signatures with \texorpdfstring{$(z,t)=(12,13)$}{z=12 and t=13}}
For $1\le s\le10$ the polynomial may have absolute value greater
than one. We bound its possible integer values, sieve them modulo
small primes, and test the remaining values on real intervals.

\smallskip
\noindent\emph{(i) A finite list of integers.}
Put $U=1915/10000$, so $2^{31}U^{13}>1$. Set $\rho=w/U\in(0,1)$.
Using \eqref{eq:tail} with $K$ starting at $200$ and increasing
by $16$, stop when $E=M(U/R)^{K+1}<10^{-53}$. We verify that
$c_b=0$ for $b\le0$ and find the first nonzero coefficient
$c_\ell$ with $1\le\ell\le K$. Then
\[
 Q(\rho)=\sum_{b=\ell}^K c_bU^b\rho^b,\qquad
 |P-Q(\rho)|\le E\rho^{K+1}.
\]
In particular $m=P$ is an integer with
$|m|\le\lfloor\sum_{b=\ell}^K |c_b|U^b+E\rfloor$.
For successive primes $p<500$, enumerate all solutions of
\eqref{eq:system} over $\mathbb F_p$, including coordinates equal
to zero. Keep only those $m$ whose residues are attained by $P$.
The sieve may stop once at most two integers remain.

\smallskip
\noindent\emph{(ii) Interval tests.}
For each survivor $m\ne0$ consider $Q(\rho)-m$. For $m=0$ use
$Q(\rho)/\rho^\ell$. In either case the absolute value must be at
most $E$ at a solution, since $K+1>\ell$. Starting with $[0,1]$,
evaluate the polynomial by Horner's rule with interval endpoints
rounded outwards to multiples of $2^{-240}$. Discard any interval
whose image misses $[-E,E]$. Bisect each remaining interval unless
the next step applies.

\smallskip
\noindent\emph{(iii) Direct tests.}
On a closed interval $[a/d,b/d]$ with $a>0$, the possible integer
hypotenuses satisfy
\[
 \max\left\{2^{31}+1,\left\lceil\left(\frac{d}{Ub}\right)^{13}\right\rceil\right\}
 \le W\le\left\lfloor\left(\frac{d}{Ua}\right)^{13}\right\rfloor .
\]
If there are at most four such integers, test them directly.
For each $W$, binary search finds the largest integer $X$ with
$X^{13}<W^{12}$. Decrease $X$ while $X^{13}>W^{12}-W^s$,
testing the square condition and both equations at every step.
The interval routine fails if it cannot resolve an interval within
$240$ bisections along its path.

The table records the last prime used and the surviving integers.
The final two columns count all intervals visited and all direct
tests, with multiplicities. Every interval was resolved.

\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
$s$ & Last prime & Surviving integers & Intervals & Direct tests of $W$\\
\midrule
1 & 101 & $-14996,\ 17394$ & 2 & 0\\
2 & 131 & $0$ & 95 & 4\\
3 & 113 & $-20918$ & 1 & 0\\
4 & 127 & $0$ & 113 & 5\\
5 & 71 & $-1477,\ -749$ & 2 & 0\\
6 & 89 & $0$ & 3 & 0\\
7 & 37 & $-39,\ -4$ & 68 & 4\\
8 & 43 & $0$ & 1 & 0\\
9 & 2 & $0$ & 1 & 0\\
10 & 13 & $0$ & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:runge}]
The elementary reductions and the calculation in
Sections~\ref{sec:small}--\ref{sec:cert} give the result for $z\le8$.
The finite tests in this section cover $W\le B$ for $9\le z\le12$.
For $W>B$ the ordinary certificates settle all cases with $z\le11$
and $54$ of the $65$ signatures at $z=12$. The interval calculation
settles ten more. The only signature left is $(11,12,13)$ with
$W>2^{31}$, as claimed.
\end{proof}

\note{The last signature.}
For completeness, the height argument is especially short in this
case. By \eqref{eq:split}, $n=e_2^{11}$ and
\[
                   e_1^{11}+d^{13}e_2^{11}=c^{12}.
\]
We may take $E=1$ in Proposition~\ref{prop:height}. As in
Section~\ref{sec:large}, $12\log c<30$, so $c<13$. The only
primitive triangle in this range is $(3,4,5)$. If $e_2>1$, then
$d^{13}e_2^{11}\ge3^{13}2^{11}>5^{12}$. If $e_2=1$, then $d^2$
divides both $c^{12}-e^{12}$ and $c^{12}-e^{11}$. Thus $d^2\mid e-1$,
which is impossible since $1<e<c<d^2$.

\appendix
\section{A direct check of the height argument}\label{sec:direct}

We derive the case of Proposition~\ref{prop:height} needed
here directly from the underlying cyclic inequality. The local tests
explain the coefficients
$11/24$ and $5/6$. We use the extra condition $\gcd(C,6)=1$,
automatic for $C=c^z$ since a primitive hypotenuse is odd and a sum of
two squares divisible by $3$ has both summands divisible by $3$.

\note{Form of the input.}
Apply \src{Cyclic/Global}{Global Shape.Local} from \cite{OAI}
as in Lemma~\ref{lem:fiber}, with the hexagonal shape,
a primitive cube root of unity, and parameter $q=31/8$. Set
\[
    a=\sqrt A,\qquad b=\sqrt{-B},\qquad r=a/b,\qquad
    \mathcal R=\{r,-r,r^{-1},-r^{-1}\}.
\]
Take the two pairs $(a,b),(-a,b)$. The set $\mathcal R$ is invariant
under conjugacy and inversion and avoids $0,1,-1$ since $r^2=-A/B<0$.
In every complex embedding the archimedean expression is
$\log(|a|^{2/3}+|b|^{2/3})=\log(A^{1/3}+B^{1/3})$. At every finite
place $\min(v_p(a),v_p(b))=0$ by coprimality, so the function
\lean{cap} can be taken to be zero at all primes.

For these data the cyclic inequality gives
\begin{equation}\label{eq:direct}
 \sum_p G_p\log p\le H_\infty+\tfrac12\log3+
       \max\{0,\log6+\mathcal B(q)\}
\end{equation}
whenever $G$ is finitely supported and, in every $p$-adic embedding,
$G_p$ is bounded above by the mean of admissible gains for $r,-r$.
Here $H_\infty=H_\infty(A,B)$ is as in Section~\ref{sec:estimate},
$\log6$ bounds $\log(3|\mathcal R|/2)$, and
\[
 \mathcal B(q)=2\log q+
 2\left(\frac{q}{q-1}\log q-\log(q-1)\right)-4.83.
\]
The two admissibility tests we need are the following specializations
of \src{Cyclic/Local}{Shape.Local}. Derivative estimates refer to every
jet in Section~\ref{sec:estimate}. Write $\delta_p=v_p(3)/2$.

\note{Test 1.}
For $x=\pm r$, let $m=v_p(x)$ and let $D\ge0$ satisfy
$v_p(\partial x)\ge m-D$. Then we may use the gain
\[
                  -\delta_p+\min(0,|m|/3-D).
\]

\note{Test 2.}
Suppose $p>3$, $\varepsilon=\pm1$, $v_p(x-\varepsilon)\ge h>0$
and $v_p(\partial(x-\varepsilon))\ge h-1$. For $0\le d\le h-1$
we may use
\[
 \frac{2}{q-1}\left(\lambda_\varepsilon\sqrt{q\,d(2h-d)}-h\right),
 \qquad
 \lambda_+=(3/4)^{1/8},\quad \lambda_-=12^{-1/8}.
\]
Here the two arguments of \lean{score} after the weight are $h,d$.

\note{Evaluation of the tests.}
Keep $\tau_p=(5/6)v_p(E)$ and $j=11/24$. We claim that one can take
\[
     G_p=jv_p(C)-\tau_p-v_p(2)-\delta_p .
\]
For a fixed prime and an arbitrary jet $\partial$, put
$\ell(x)=\partial x/x$ for $x\ne0$. The product rule gives
\[
           |\ell(xy)-\ell(x)-\ell(y)|_p\le1.
\]
In particular the same estimate controls quotients, by writing
$x=(x/y)y$.

Suppose first that $p\nmid C$. Set $u=v_p(A)$, $v=v_p(B)$.
The integer estimates in Section~\ref{sec:estimate} give
\[
 v_p(\ell(A))\ge-\tau_p-u/6,\qquad
 v_p(\ell(-B))\ge-\tau_p-v/6.
\]
For $x=\pm r$ use $x^2=A/(-B)$ and then compare $\ell(x^2)$
to $2\ell(x)$. It follows that
\[
     v_p(\ell(x))\ge-D,\qquad D=\tau_p+(u+v)/6+v_p(2).
\]
Since $|v_p(x)|=|u-v|/2=(u+v)/2$, Test~1 gives precisely
$-\delta_p-\tau_p-v_p(2)$ for each of the two signs.

Now let $p\mid C$, so $p>3$ and $h=v_p(C)\ge9$. Both $A$ and $B$
are units, hence so is $x$. Since $2$ is a unit, the identity
\[
                     (x-1)(x+1)=-C/B
\]
shows that one of $x-1,x+1$ has order $h$ and the other has order zero.
Write $x-\varepsilon$ for the former. The quotient and square estimates
on $x^2=A/(-B)$ now give $v_p(\partial x)\ge0$, since $p\ne2$.
The sum rule gives $v_p(\partial(x+\varepsilon))\ge0$ as well.
Meanwhile $v_p(\ell(-C/B))\ge-1$ by the integer estimates. Applying
the product estimate to the displayed factorization gives
$v_p(\ell(x-\varepsilon))\ge-1$ and hence
$v_p(\partial(x-\varepsilon))\ge h-1$.

Use Test~2 with $d=8h/9\le h-1$. Replacing $x$ by $-x$ interchanges
the signs. The mean of the two gains is
\[
    h\frac8{23}
    \left[\frac{\sqrt{310}}9\bigl(\lambda_++\lambda_-\bigr)-2\right]
    \ \ge\ jh\ \ge\ G_p .
\]
This proves the claim, uniformly in the embedding. Substituting into
\eqref{eq:direct} and moving the losses at $2,3$ to the right gives
the constant
\[
            \log6+\max\{0,\log6+\mathcal B(31/8)\}<3.002 .
\]
For an exact check of the constant one may use, for $x\ge1$ and
$u=(x-1)/(x+1)$,
\[
 0\le\log x-2\sum_{i=0}^{99}\frac{u^{2i+1}}{2i+1}
 \le \frac{2u^{201}}{201(1-u^2)} .
\]
The resulting rational upper bound is less than $3.001889$.
This recovers \eqref{eq:height} for the required sums.\hfill$\square$

\section{Reproducibility}\label{sec:reproduce}

\note{Main computation.}
From the directory containing the ancillary files, run
\begin{center}
\lean{python3 verify.py}
\end{center}
with Python 3.10 or later. All verification programs use only the
standard library. The script \lean{constants.py} checks the rational
bounds. The two scripts \lean{verify\_finite.py} and
\lean{verify\_certificates.py} check the finite ranges and the $114$
polynomials, respectively. The driver compares their output with
\lean{expected.json}. Each key in
\lean{certificates.json} has the form \lean{s-z-t}. Each row
$[i,j,k,a_{ijk}]$ represents $a_{ijk}X^iW^jY^k$. The verifier derives
the required keys from \eqref{eq:signatures}.

\note{Construction of the polynomials.}
We used monomials with $0\le i<t$, $0\le k\le1$, $j\ge0$ and a bound
on $iz+t(j+k)$. The vanishing of the Laurent coefficients in
nonpositive degrees gives a rational linear system. We searched
its integer kernel by lattice reduction, adding coordinates to
penalize large positive-degree terms at $U$. The program
\lean{discover.py} reproduces the search for the first $114$
polynomials. Only the explicit polynomials and the exact checks
enter the proof.

\note{Additional computations.}
Run \lean{python3 verify.py --extended} to include the tests
of Section~\ref{sec:extended}. The search uses Python integers.
It corrects each initial root estimate until $(W-1)^z\le X^t<W^z$
holds exactly. Use \lean{--jobs 4} to run the search on four cores.
The programs \lean{verify\_extended.py} and \lean{intervals.py}
check the $269$ polynomials in \lean{extended.json}.

The command \lean{python3 verify.py --all} also runs three
cross-checks. A calculation by Lagrange inversion, following
\cite[\S5]{PM}, matched all $24\,636$ Laurent coefficients of the
first $114$ polynomials through their respective cutoffs. An independent
enumeration by squared legs recovered all $101\,364$ triangles.
For the large exponents it considered all divisors of $e$ as candidates
for $e_2$, took exact $(z-s)$th roots of $e_2^s$ when possible, and
tested the original equation before cancellation. The final check
applies the height method to $z=8$ with $M=8$ and $j=16/35$.
The program \lean{check\_z8.py} gives the bounds for this check.

\note{Scope of verification.}
The Lean declarations used in Section~\ref{sec:estimate} and
Appendix~\ref{sec:direct} are linked to the revision in \cite{OAI}.
Sutherland \cite{MIT} reports independent checks of the Beal and
Fermat targets at that revision. The specialization to the present
equation and the computational proof given here have not been
formalized in Lean.

\section*{Use of artificial intelligence}
The author used OpenAI's ChatGPT and Codex to help prepare the
manuscript, check the specialization of the height inequality against
the cited source code, and organize and rerun the computations.
The author is responsible for the mathematical claims and their
presentation.


\begin{thebibliography}{9}
\raggedright

\bibitem{Jes}
L.~Je\'smanowicz, \emph{Several remarks on Pythagorean numbers},
Wiad. Mat. \textbf{1} (1955/56), 196--202 (in Polish).

\bibitem{OAI}
OpenAI, \emph{Lean development of Beal's conjecture},
\href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Beal}{\texttt{openai/math}, directory \texttt{lean/OAI/NumberTheory/Beal}},
December 2026, commit
\texttt{d8a83e95f2784780115951f4e26343f0de305676}.

\bibitem{PM}
S.~Pineda Montoya, \emph{Je\'smanowicz's equation for integer right
triangles. Runge certificates and dihedral height bounds},
\href{https://hexagonmath.org/pdf/2612.02700v1}{Hexagon 2612.02700v1},
December 2026.

\bibitem{Styer}
R.~Styer, \emph{At most one solution to $a^x+b^y=c^z$ for some ranges
of $a,b,c$}, Glas. Mat. Ser. III \textbf{59}(79) (2024), no.~2,
277--298. \href{https://doi.org/10.3336/gm.59.2.02}{doi:10.3336/gm.59.2.02}.

\bibitem{MIT}
A.~V.~Sutherland, \href{https://math.mit.edu/~drew/beal/}{\emph{Beal's
conjecture and Fermat's Last Theorem. Verification status}}, MIT,
updated December 15, 2026.

\end{thebibliography}
\end{document}